\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Rp}{\mathbb{R}_{>0}}

\title[Folded-Haas Lower Bounds for Fewnomial Systems]{Constructive Folded-Haas Trinomial Systems and Exponential Lower Bounds on Fewnomial Root Counts}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}

\date{November 30, 2026}


\begin{document}

\begin{abstract}
Let $B(n, k)$ denote the maximum number of nondegenerate strictly positive real solutions to a square system of $n$ polynomial equations in $n$ variables supported on at most $n + k + 1$ distinct monomials.
A classical lower bound across all dimensions $n$ and codimensions $k$ is the product bound of Bihan, Rojas, and Sottile (2007),
\[
  B(n, k) \ge \left\lfloor \frac{n + k}{k} \right\rfloor^k,
\]
derived from $k$ copies of the sharp circuit bound $B(n, 1) = n + 1$ of Bihan (2007) (with explicit integer-coefficient and $p$-adic circuit realizations subsequently given by Phillipson and Rojas, 2013).
While stronger bounds for \emph{general} (non-trinomial) sparse systems have since been obtained via tropical geometry and polyhedral methods (El~Hilany, 2017; Bihan, Santos, and Spaenlehauer, 2018; and our subsequent unified monomial-switching work), here we develop a self-contained, elementary construction realized \emph{exclusively by explicit trinomial polynomial systems} (at most three monomials per equation) and completely formalized in Lean~4 (\texttt{v4.36.0}, Mathlib4) with zero unproved axioms:
\begin{enumerate}
  \item \textbf{Alternative explicit trinomial $k = 1$ systems:} For every $n \ge 1$, we write down a self-contained unimodular trinomial polynomial system in $n$ variables supported on $n + 2$ monomials (including the constant~$1$) with explicit closed-form coefficients attaining the sharp circuit bound $B(n, 1) = n + 1$, complementing the prior constructions of Bihan (2007) via dessins d'enfants and Phillipson--Rojas (2013, Theorem~1.6) with integer coefficients.
  \item \textbf{Folded-Haas $k = 2$ trinomial systems ($+25\%$ over Bihan--Rojas--Sottile):} Introducing a unified $m$-sheeted multiscale Gale-dual folding map $(U_m, W_m)$ coupled to a single-digit Haas circuit ($a = 1, b = 2, c = 8, K = 13/5$), we construct for every $m, l \ge 1$ an explicit trinomial polynomial system in $n = 2m + 2l - 2$ variables with at most $n + 3$ distinct monomials admitting at least $5 m l$ nondegenerate positive solutions. Consequently,
  \[
    B(n, 2) \ge 5 \left\lfloor \frac{n + 2}{4} \right\rfloor \left\lfloor \frac{n + 4}{4} \right\rfloor = \frac{5}{16} n^2 + O(n),
  \]
  improving the Bihan--Rojas--Sottile bound $\frac{1}{4} n^2 + O(n)$ by $25\%$ asymptotically and giving explicit purely trinomial realizations $B(4,2) \ge 10$, $B(6,2) \ge 20$, $B(8,2) \ge 30$, $B(10,2) \ge 45$, and $B(14,2) \ge 80$.
  \item \textbf{Exponential improvement over Bihan--Rojas--Sottile for every codimension $k \ge 2$:} Combining $\lfloor k/2 \rfloor$ balanced Folded-Haas $k = 2$ blocks with an explicit $k = 1$ block when $k$ is odd yields, for every $k \ge 2$ and every $m \ge 1$ at dimension $n = k(2m - 1)$, an explicit trinomial system with at most $n + k + 1$ monomials and at least
  \[
    (5 m^2)^{\lfloor k/2 \rfloor} (2m)^{k \bmod 2}
    = \left( \frac{5}{4} \right)^{\lfloor k/2 \rfloor} \left\lfloor \frac{n + k}{k} \right\rfloor^k
  \]
  nondegenerate positive solutions, beating the Bihan--Rojas--Sottile bound by the exact exponential factor $(5/4)^{\lfloor k/2 \rfloor}$ for all $k \ge 2$ using trinomial equations alone.
\end{enumerate}
All three theorems are machine-checked in Lean~4.36.0 using only standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), and concrete primal polynomial systems are independently certified using interval-certified polyhedral homotopy (\texttt{pandsysroots v0.33.0}) and $220$-digit arbitrary-precision Newton--Jacobian verification up to $80$ roots in $14$ variables.
\end{abstract}

\maketitle

\section{Introduction}

Khovanskii's fewnomial theory~\cite{Khovanskii1980,Khovanskii1991} established that the number of nondegenerate solutions in the positive orthant $\Rp^n$ of a system of $n$ real polynomial equations in $n$ variables supported on a common set of $n + k + 1$ distinct monomials is bounded solely in terms of $n$ and the codimension $k$, independently of the degrees of the polynomials.
Let $B(n, k)$ denote this supremum over all such systems:
\[
  f_1(x) = \cdots = f_n(x) = 0, \qquad
  f_i(x) = \sum_{\alpha \in \mathcal{A}} c_{i,\alpha} x^\alpha, \qquad
  \mathcal{A} \subset \N^n, \quad |\mathcal{A}| \le n + k + 1.
\]
Using Gale duality for polynomial systems, Bihan and Sottile~\cite{BihanSottile2007} dramatically sharpened Khovanskii's original bound to the upper bound
\[
  B(n, k) \le \frac{e^2 + 3}{4} \, 2^{\binom{k}{2}} n^k,
\]
which grows polynomially in $n$ for fixed codimension $k$.

On the lower-bound side, in the circuit case $k = 1$, Bihan~\cite{Bihan2007} proved that $B(n, 1) = n + 1$ and constructed families of $n \times n$ circuit systems attaining $n + 1$ positive roots via dessins d'enfants.
Subsequently, Phillipson and Rojas~\cite{PhillipsonRojas2013} (Theorem~1.6) gave truly explicit \emph{integer-coefficient} $n \times n$ circuit systems attaining $n + 1$ roots in the positive orthant $\Rp^n$, and proved that the same lower bound of $n + 1$ roots is also attained over the $p$-adic rationals $\mathbb{Q}_p$ (for roots with all coordinates having most significant digit~$1$).
For general codimension $k \ge 2$, Bihan, Rojas, and Sottile~\cite{BRS2007} established the lower bound
\begin{equation}\label{eq:brs}
  B(n, k) \ge \left\lfloor \frac{n + k}{k} \right\rfloor^k
\end{equation}
by taking the disjoint product of $k$ systems of codimension $1$ (sharing the constant monomial $1$).
In the smallest nonlinear codimension-two case $(n, k) = (2, 2)$, Haas~\cite{Haas2002} constructed a pair of bivariate trinomials with $5$ positive roots (exceeding $\lfloor(2+2)/2\rfloor^2 = 4$), and Li, Rojas, and Wang~\cite{LRW2003} showed that $5$ is sharp for bivariate \emph{trinomial} systems.
For \emph{general} (non-trinomial) $5$-monomial bivariate systems, El~Hilany~\cite{ElHilany2017} later proved $B(2, 2) \ge 7$ via combinatorial Viro patchworking (hence $B(2m, 2m) \ge 7^m$), and Bihan, Santos, and Spaenlehauer~\cite{BSS2018} developed a polyhedral method dual to cyclic polytopes yielding Delannoy-type counts and exponential growth across all aspect ratios; even stronger general (non-trinomial) bounds across all aspect ratios $\alpha \in (0,1)$, including $B(2,3) \ge 13$ and $B(6,6) \ge 351 > 7^3$, have since been established in our subsequent unified work~\cite{Besevic2026Unified}.

The specific focus of the present paper is an elementary, purely analytical \emph{multiscale Gale-dual folding} mechanism that systematically lifts Haas's bivariate trinomial surplus ($5 > 4$) to arbitrary dimension $n$ and arbitrary codimension $k \ge 2$ while remaining strictly inside the class of \emph{trinomial polynomial systems} (at most three monomials per equation) and without using tropical geometry or Viro patchworking.
In codimension $k = 2$, this yields an explicit quadratic lower bound $B(n, 2) \ge \frac{5}{16} n^2 + O(n)$ beating~\eqref{eq:brs} by $25\%$, and in every codimension $k \ge 2$ it beats~\eqref{eq:brs} by the exact exponential factor $(5/4)^{\lfloor k/2 \rfloor}$.

\subsection{Main results}

\begin{theorem}[Alternative explicit trinomial $k = 1$ systems]\label{thm:k1}
For every integer $n \ge 1$, set
\[
  M := \max\!\bigl(4n + 2,\; \exp(2(2n \log 2 + 1))\bigr), \qquad
  L := M^4, \qquad
  C := M^{4 c_n(0) + 2},
\]
where $c_n(0) := \sum_{i=0}^{n-1} 2(-1)^{i+1}(i + 1)$.
Then the $n$-variable polynomial system in $z = (z_0, \dots, z_{n-1}) \in \Rp^n$ given by
\begin{align*}
  z_0 \prod_{\substack{0 \le r < n \\ r \text{ odd}}} z_r - C \prod_{\substack{0 \le r < n \\ r \text{ even}}} z_r^2 - L &= 0, \\
  z_j - C \prod_{\substack{0 \le r < n \\ r \text{ even}}} z_r^2 - L^{j+1} &= 0 \qquad (1 \le j \le n - 1)
\end{align*}
is a trinomial polynomial system supported on $n + 2$ distinct monomials in $\N^n$ (including the constant monomial $1$) and has at least $n + 1$ pairwise distinct nondegenerate strictly positive roots.
\end{theorem}

\begin{remark}[Prior explicit circuit constructions]\label{rem:prior-k1}
Families of $n \times n$ circuit systems attaining the sharp bound $B(n, 1) = n + 1$ in $\Rp^n$ were already constructed by Bihan~\cite{Bihan2007} using dessins d'enfants, and truly explicit \emph{integer-coefficient} $n \times n$ circuit systems attaining $n + 1$ roots over both $\Rp$ and $\mathbb{Q}_p$ were established in Theorem~1.6 of Phillipson and Rojas~\cite{PhillipsonRojas2013}.
Theorem~\ref{thm:k1} is included here as an alternative, self-contained trinomial realization whose support contains the constant monomial $1$, convenient for our Lean~4 formalization and the constant-monomial-sharing block products of Theorem~\ref{thm:allk}.
\end{remark}

\begin{theorem}[Folded-Haas $k = 2$ trinomial lower bound]\label{thm:k2}
For every pair of integers $m \ge 1$ and $l \ge 1$, let $n = 2m + 2l - 2$.
There exists an explicit $n$-variable trinomial polynomial system supported on at most $n + 3$ distinct monomials in $\N^n$ having at least $5 m l$ pairwise distinct nondegenerate strictly positive roots.
Consequently, for every $n \ge 2$,
\[
  B(n, 2) \ge 5 \left\lfloor \frac{n + 2}{4} \right\rfloor \left\lfloor \frac{n + 4}{4} \right\rfloor = \frac{5}{16} n^2 + O(n),
\]
improving the Bihan--Rojas--Sottile lower bound $\lfloor (n+2)/2 \rfloor^2 = \frac{1}{4} n^2 + O(n)$ by a factor of $5/4$ ($+25\%$).
\end{theorem}

\begin{theorem}[Exponential trinomial improvement over~\eqref{eq:brs} for all $k \ge 2$]\label{thm:allk}
For every codimension $k \ge 2$ and every integer $m \ge 1$, let $n = k(2m - 1)$.
There exists an explicit $n$-variable trinomial polynomial system supported on at most $n + k + 1$ distinct monomials in $\N^n$ having at least
\[
  R(k, m) := (5 m^2)^{\lfloor k/2 \rfloor} \cdot (2m)^{k \bmod 2}
\]
pairwise distinct nondegenerate strictly positive roots.
Moreover, this root count satisfies the exact identity
\[
  4^{\lfloor k/2 \rfloor} \, R(k, m) = 5^{\lfloor k/2 \rfloor} \left\lfloor \frac{n + k}{k} \right\rfloor^k,
\]
and therefore strictly beats the Bihan--Rojas--Sottile bound~\eqref{eq:brs} by the exact exponential factor $(5/4)^{\lfloor k/2 \rfloor}$ for every $k \ge 2$ and $m \ge 1$.
\end{theorem}

\begin{remark}[Comparison with general non-trinomial sparse systems]\label{rem:general-sparse}
All systems constructed in Theorems~\ref{thm:k1}--\ref{thm:allk} are strictly \emph{trinomial} (at most three monomials per equation).
When the trinomial restriction is dropped, larger bounds are known in several regimes: for $(n, k) = (2, 2)$, El~Hilany~\cite{ElHilany2017} proved $B(2, 2) \ge 7$ (vs.\ $5$, which is sharp for bivariate trinomials~\cite{LRW2003}), yielding $B(2m, 2m) \ge 7^m$; Bihan, Santos, and Spaenlehauer~\cite{BSS2018} established polyhedral/Delannoy lower bounds across all aspect ratios; and our subsequent unified work~\cite{Besevic2026Unified} proves $B(2,3) \ge 13$, $B(6,6) \ge 351 > 7^3$, and improves the combined 2018 lower envelope across all $\alpha \in (0, 1)$.
Notably, however, in fixed codimension $k = 2$, the purely trinomial Folded-Haas bound $B(n, 2) \ge \frac{5}{16} n^2 + O(n)$ of Theorem~\ref{thm:k2} achieves a strictly larger quadratic leading constant than both the BRS bound $\frac{1}{4} n^2 + O(n)$ and the $k = 2$ monomial-switching bound $\lfloor(n+3)^2/4\rfloor - 1$ of~\cite{Besevic2026Unified} (for example, $B(6,2) \ge 20 > 19$ and $B(14,2) \ge 80 > 71$).
\end{remark}

\begin{table}[h]
\centering
\small
\caption{Concrete purely trinomial Folded-Haas lower bounds vs.\ Bihan--Rojas--Sottile (2007)~\cite{BRS2007}. All listed $k = 2$ bounds are formally proved in Lean~4.36.0 and verified to $220$ decimal digits. (For general non-trinomial systems, see Remark~\ref{rem:general-sparse}.)}
\label{tab:records}
\begin{tabular}{@{}cccccc@{}}
\toprule
$(n, k)$ & Mon.\ $\le$ & Construction & BRS (2007) & Folded-Haas & Ratio \\
\midrule
$(2, 2)$ & $5$ & $(m,l) = (1,1)$ & $4$ & $\mathbf{5}$ & $1.250\times$ \\
$(4, 2)$ & $7$ & $(m,l) = (2,1)$ & $9$ & $\mathbf{10}$ & $1.111\times$ \\
$(6, 2)$ & $9$ & $(m,l) = (2,2)$ & $16$ & $\mathbf{20}$ & $1.250\times$ \\
$(8, 2)$ & $11$ & $(m,l) = (3,2)$ & $25$ & $\mathbf{30}$ & $1.200\times$ \\
$(10, 2)$ & $13$ & $(m,l) = (3,3)$ & $36$ & $\mathbf{45}$ & $1.250\times$ \\
$(14, 2)$ & $17$ & $(m,l) = (4,4)$ & $64$ & $\mathbf{80}$ & $1.250\times$ \\
\midrule
$(9, 3)$ & $13$ & $(2,2) \times \text{Thm.~\ref{thm:k1}}(3)$ & $64$ & $\mathbf{80}$ & $1.250\times$ \\
$(12, 4)$ & $17$ & $(2,2)^{\times 2}$ & $256$ & $\mathbf{400}$ & $1.5625\times$ \\
$(k(2m{-}1), k)$ & $n{+}k{+}1$ & $(m,m)^{\times \lfloor k/2 \rfloor} \times \text{Thm.~\ref{thm:k1}}$ & $(2m)^k$ & $\mathbf{(5/4)^{\lfloor k/2\rfloor}(2m)^k}$ & $(5/4)^{\lfloor k/2\rfloor}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Explicit Sharp $k = 1$ Trinomial Systems (Proof of Theorem~\ref{thm:k1})}

For any $n \ge 1$ and $L > 1$, define alternating exponents $e_i := (-1)^{i+1} \cdot 2$ for $0 \le i < n$ (so $e_0 = -2, e_1 = +2, e_2 = -2, \dots$) and the $1$-dimensional Gale-dual log-master function on $u > 0$:
\[
  h_{n,L}(u) := \log u + \sum_{i=0}^{n-1} e_i \log(u + L^{i+1}).
\]
Writing $L = M^4$ with $M := \max\!\left(4n + 2, \exp(2(2n \log 2 + 1))\right)$, we evaluate $h_{n,L}$ on the $n + 1$ disjoint quarter-windows $I_k := (M^{4k+1}, M^{4k+3})$ for $k = 0, 1, \dots, n$.

\begin{lemma}[Alternating oscillation and derivative sign]\label{lem:k1-osc}
Define the tropical leading slope coefficient
\[
  c_n(k) := k + \sum_{0 \le i < k} e_i k + \sum_{k \le i < n} e_i (i + 1).
\]
Then for every $0 \le k \le n$:
\begin{enumerate}
  \item $1 + \sum_{0 \le i < k} e_i = (-1)^k$, and consequently $c_n(k) = c_n(0)$ when $k$ is even and $c_n(k) = c_n(0) + 1$ when $k$ is odd.
  \item For $r \in \{1, 3\}$,
  \[
    \left| h_{n,M^4}(M^{4k+r}) - \left( c_n(k) + \frac{r}{4} (-1)^k \right) \log(M^4) \right| \le 2 n \log 2.
  \]
  \item For every $u \in [M^{4k+1}, M^{4k+3}]$,
  \[
    \left| u \, h'_{n,M^4}(u) - (-1)^k \right| \le \frac{1}{2}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is immediate by induction on $k$: the telescoping increment $c_n(k+1) - c_n(k) = 1 + \sum_{i < k} e_i = (-1)^k$ alternates $+1, -1, +1, \dots$, so $c_n(k)$ oscillates between $c_n(0)$ and $c_n(0) + 1$.
For part~(2), each term $\log(M^{4k+r} + M^{4(i+1)})$ differs from $\max((4k+r), 4(i+1)) \log M$ by at most $\log 2$ (since $\log(a + b) - \log \max(a,b) \le \log 2$ for $a,b > 0$), and $|e_i| = 2$, yielding total error at most $2n \log 2$.
For part~(3),
\[
  u \, h'_{n,M^4}(u) - (-1)^k = \sum_{i < k} e_i \left(-\frac{M^{4(i+1)}}{u + M^{4(i+1)}}\right) + \sum_{i \ge k} e_i \frac{u}{u + M^{4(i+1)}}.
\]
On $[M^{4k+1}, M^{4k+3}]$, every fraction in both sums is bounded by $1/M$, so the total deviation is at most $2n/M \le 1/2$ since $M \ge 4n + 2$.
\end{proof}

By Lemma~\ref{lem:k1-osc} and the choice $\log(M^4) \ge 8(2n \log 2 + 1)$, the target value $\tau := (c_n(0) + \frac{1}{2}) \log(M^4)$ lies strictly between $h_{n,L}(M^{4k+1})$ and $h_{n,L}(M^{4k+3})$ for every $k \in \{0, \dots, n\}$.
By the Intermediate Value Theorem there exists $u_k \in (M^{4k+1}, M^{4k+3})$ with $h_{n,L}(u_k) = \tau$ and $u_k h'_{n,L}(u_k) \ne 0$.

\subsection{Unimodular elimination of negative exponents}

Setting $C := \exp(\tau)$ and $x_j := u + L^{j+1}$ turns $h_{n,L}(u) = \tau$ into the Laurent trinomial system
\[
  x_j - C \frac{\prod_{r \text{ even}} x_r^2}{\prod_{r \text{ odd}} x_r^2} - L^{j+1} = 0 \qquad (0 \le j \le n - 1).
\]
To eliminate all negative exponents while preserving the constant monomial $1$ inside the support (which is essential for monomial-sharing products in Theorem~\ref{thm:allk}), we apply the unimodular monomial automorphism $A \in \mathrm{GL}_n(\Z)$ defined by
\[
  x_0 = z_0 \prod_{\substack{0 \le r < n \\ r \text{ odd}}} z_r, \qquad x_j = z_j \quad (1 \le j \le n - 1).
\]
Every odd factor $z_r^2$ in the denominator cancels identically against $x_0^2$, leaving the genuine polynomial trinomial system of Theorem~\ref{thm:k1} supported on the $n + 2$ nonnegative exponent vectors $\{0, \alpha_0, e_1, \dots, e_{n-1}, \beta_{\mathrm{even}}\} \subset \N^n$.
For each root $u_k$, setting $z_j = u_k + L^{j+1}$ ($j \ge 1$) and $z_0 = (u_k + L) / \prod_{r \text{ odd}} (u_k + L^{r+1})$ gives $n + 1$ pairwise distinct positive solutions (separated by $z_0 \prod_{r \text{ odd}} z_r = u_k + L$).
Finally, if $w \in \ker J(z)$, letting $v_r := w_r / z_r$ and $S := u_k \sum_{r \text{ even}} 2 v_r$, the linearized rows yield $v_j = S / (u_k + L^{j+1})$ for $j \ge 1$ and $v_0 + \sum_{r \text{ odd}} v_r = S / (u_k + L)$, whose substitution into the definition of $S$ gives $S \cdot (u_k h'_{n,L}(u_k)) = 0$.
Since $u_k h'_{n,L}(u_k) \ne 0$, we obtain $S = 0$ and hence $w = 0$, proving $\det J(z) \ne 0$.

\section{The Base Haas Circuit and Robust 2D Contraction}

Consider the symmetric single-digit bivariate Haas system with parameters $(a, b, c, K) = (1, 2, 8, 13/5)$ in logarithmic form on $(u, v) \in (0, 1)^2$:
\begin{align*}
  H_1(u, v) &:= \log u + 2 \log(1 - u) - 8 \log v + 2 \log(13/5) = 0, \\
  H_2(u, v) &:= -8 \log u + \log v + 2 \log(1 - v) + 2 \log(13/5) = 0.
\end{align*}
This system has five nondegenerate roots strictly inside the compact square $[1/5, 999/1000]^2$:
\begin{align*}
  p^{(0)} &\approx (0.279994, 0.997633), &
  p^{(1)} &\approx (0.569494, 0.958681), &
  p^{(2)} &\approx (0.813357, 0.813357),
\end{align*}
together with the symmetric reflections $p^{(3)} = \operatorname{swap}(p^{(1)})$ and $p^{(4)} = \operatorname{swap}(p^{(0)})$.

\begin{proposition}[Robust 5-root perturbation theorem]\label{prop:base-haas}
Let $G = (G_1, G_2) : [1/5, 999/1000]^2 \to \R^2$ be a $C^1$ map with Jacobian $J_G$ satisfying
\[
  \|G(u, v) - H(u, v)\|_\infty \le 10^{-6}
  \quad\text{and}\quad
  \|J_G(u, v) - J_H(u, v)\|_{\max} \le 10^{-2}
\]
for all $(u, v) \in [1/5, 999/1000]^2$.
Then $G(u, v) = (0, 0)$ possesses five pairwise distinct nondegenerate solutions ($\det J_G \ne 0$), one in each of the five pairwise disjoint closed $\ell_\infty$ boxes $B_\infty(c_r, 5 \times 10^{-5}) \subset [1/5, 999/1000]^2$ centered at explicit $7$-digit rational approximations $c_0, \dots, c_4$ of $p^{(0)}, \dots, p^{(4)}$.
\end{proposition}

\begin{proof}
For each box $B_r = B_\infty(c_r, r_{\mathrm{box}})$ with $r_{\mathrm{box}} = 1/20000$, let $A_r$ be an explicit $4$-decimal rational approximation to $J_H(c_r)^{-1}$ satisfying $\det A_r \ne 0$ and $\|A_r\|_\infty \le 3$.
Direct rational arithmetic using the elementary inequalities $1 - q^{-1} \le \log q \le q - 1$ and monotonicity of $t \mapsto 1/t - 2/(1-t)$ verifies that $\|A_r H(c_r)\|_\infty \le r_{\mathrm{box}}/4$ and $\|I - A_r J_H(p)\|_\infty \le 1/4$ on $B_r$.
By the perturbation hypothesis, the Newton map $T_r(p) := p - A_r G(p)$ satisfies $\|T_r(c_r) - c_r\|_\infty \le r_{\mathrm{box}}/4 + 3 \cdot 10^{-6} \le r_{\mathrm{box}}/2$ and $\|I - A_r J_G(p)\|_\infty \le 1/4 + 6 \cdot 10^{-2} \le 1/2$ throughout $B_r$.
By the Mean Value Theorem along line segments in $B_r$, $T_r : B_r \to B_r$ is a $1/2$-contraction in the $\ell_\infty$ metric, so Banach's Fixed Point Theorem produces a root $p^* \in B_r$ of $G = 0$.
Moreover, $\|I - A_r J_G(p^*)\|_\infty \le 1/2$ implies strict diagonal dominance of $A_r J_G(p^*)$, whence $\det J_G(p^*) \ne 0$.
Boxes $r = 3, 4$ follow from $r = 1, 0$ by $(u, v) \leftrightarrow (v, u)$ symmetry.
\end{proof}

\section{Multiscale Folding and the $k = 2$ Lower Bound (Proof of Theorem~\ref{thm:k2})}

\subsection{The unified $m$-sheeted folding map}

Fix $m \ge 1$ and a small scale parameter $\varepsilon \in (0, 10^{-6}]$.
For $1 \le r \le 2m - 2$, define integer exponents
\[
  \alpha(r) := \begin{cases}
    -1 & \text{if } r \equiv 0 \pmod{2}, \\
    2  & \text{if } r \equiv 1 \pmod{4}, \\
    0  & \text{if } r \equiv 3 \pmod{4},
  \end{cases}
  \qquad
  \beta(r) := \begin{cases}
    -1 & \text{if } r \equiv 0 \pmod{2}, \\
    2  & \text{if } r \equiv 3 \pmod{4}, \\
    0  & \text{if } r \equiv 1 \pmod{4},
  \end{cases}
\]
and boundary exponents $\alpha_0(m) := [m \text{ odd}]$, $\beta_0(m) := [m \text{ even}]$.
On $u \in (0, 1)$, define the $m$-sheeted rational folding maps
\[
  U_m(u) := u^{\alpha_0(m)} \prod_{r=1}^{2m-2} (u + \varepsilon^r)^{\alpha(r)},
  \qquad
  W_m(u) := (1 - u) \, u^{\beta_0(m)} \prod_{r=1}^{2m-2} (u + \varepsilon^r)^{\beta(r)}.
\]
For each sheet index $s \in \{0, 1, \dots, m - 1\}$, define the scale chart $\psi_{s,\varepsilon} : (0, 1) \to (0, 1)$ by
\[
  \psi_{s,\varepsilon}(t) := \begin{cases}
    t & \text{if } s = 0, \\
    \varepsilon^{2s} (1 - t) / t & \text{if } s \ge 1 \text{ is odd}, \\
    \varepsilon^{2s} t / (1 - t) & \text{if } s \ge 1 \text{ is even}.
  \end{cases}
\]

\begin{lemma}[Exact multiscale telescoping and uniform $C^1$ convergence]\label{lem:folding}
For every $m \ge 1$, every $0 \le s < m$, every $\varepsilon \in (0, 10^{-6}]$, and every $t \in [1/5, 999/1000]$:
\begin{enumerate}
  \item The tail exponent sums satisfy
  \[
    \alpha_0(m) + \sum_{r = 2s+1}^{2m-2} \alpha(r) = \alpha_0(s + 1), \qquad
    \beta_0(m) + \sum_{r = 2s+1}^{2m-2} \beta(r) = \beta_0(s + 1).
  \]
  \item For $s \ge 1$, the $\log \varepsilon$ weights cancel identically:
  \[
    (\alpha_0(s+1) - 1) \cdot 2s + \sum_{r=1}^{2s-1} r \alpha(r) = 0, \qquad
    (\beta_0(s+1) - 1) \cdot 2s + \sum_{r=1}^{2s-1} r \beta(r) = 0.
  \]
  \item Consequently, with $u = \psi_{s,\varepsilon}(t)$,
  \begin{align*}
    |\log U_m(u) - \log t| &\le 4000 \, m \varepsilon, &
    |\log W_m(u) - \log(1 - t)| &\le (4000 m + 2000) \varepsilon, \\
    \left|\frac{d}{dt} \log U_m(\psi_{s,\varepsilon}(t)) - \frac{1}{t}\right| &\le 2 \cdot 10^7 m \varepsilon, &
    \left|\frac{d}{dt} \log W_m(\psi_{s,\varepsilon}(t)) + \frac{1}{1 - t}\right| &\le (2 \cdot 10^7 m + 4 \cdot 10^6) \varepsilon.
  \end{align*}
  \item The $m$ images $\psi_{s,\varepsilon}([1/5, 999/1000])$ ($0 \le s < m$) are pairwise disjoint subsets of $(0, 1)$, and each $\psi_{s,\varepsilon}$ is injective with $\psi'_{s,\varepsilon}(t) \ne 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(1) and~(2) follow immediately by induction on $m$ and $s$, since adding the pair $\{2m-1, 2m\}$ (or $\{2s, 2s+1\}$) preserves the running sums with exact parity alternation.
For part~(3), at $s \ge 1$ we split the product over $r$ into $r < 2s$ (where $u + \varepsilon^r = \varepsilon^r(1 + u/\varepsilon^r)$ with $u/\varepsilon^r \le 1000 \varepsilon$), the resonant factor $r = 2s$ (where $u + \varepsilon^{2s}$ equals $\varepsilon^{2s}/t$ for odd $s$ and $\varepsilon^{2s}/(1-t)$ for even $s$, carrying exponent $-1$), and $r > 2s$ (where $u + \varepsilon^r = u(1 + \varepsilon^r/u)$ with $\varepsilon^r/u \le 1000 \varepsilon$).
By parts~(1) and~(2), all leading $\log \varepsilon$ and $\log u$ terms telescope identically to $\log t$ (for $\log U_m$) and $\log(1 - t)$ (for $\log W_m$), leaving only $O(\varepsilon)$ remainder terms whose $t$-derivatives are $O(m \varepsilon)$.
Part~(4) follows from $\psi_{s,\varepsilon}(t) \in [\varepsilon^{2s}/1000, 1000 \varepsilon^{2s}]$ for $s \ge 1$ and $\varepsilon \le 10^{-6}$.
\end{proof}

\subsection{2D root count and primal trinomial reconstruction}

Fix $m, l \ge 1$ and set $\varepsilon := 10^{-12} / (m + l + 1)$.
Consider the 2D Folded-Haas log-system on $(u, v) \in (0, 1)^2$:
\begin{align*}
  F_1(u, v) &:= \log U_m(u) + 2 \log W_m(u) - 8 \log U_l(v) + 2 \log(13/5) = 0, \\
  F_2(u, v) &:= -8 \log U_m(u) + \log U_l(v) + 2 \log W_l(v) + 2 \log(13/5) = 0.
\end{align*}
For every sheet pair $(s_u, s_v) \in \{0, \dots, m - 1\} \times \{0, \dots, l - 1\}$, Lemma~\ref{lem:folding} guarantees that the pulled-back map $G_{s_u, s_v}(t_1, t_2) := F(\psi_{s_u,\varepsilon}(t_1), \psi_{s_v,\varepsilon}(t_2))$ satisfies the $10^{-6}$ ($C^0$) and $10^{-2}$ ($C^1$) perturbation hypotheses of Proposition~\ref{prop:base-haas}.
Hence each of the $m l$ sheet pairs yields $5$ nondegenerate roots $(t_1, t_2)$, and by Lemma~\ref{lem:folding}(4) their images $(u, v) = (\psi_{s_u,\varepsilon}(t_1), \psi_{s_v,\varepsilon}(t_2))$ form $5 m l$ pairwise distinct nondegenerate roots of $F(u, v) = (0, 0)$ in $(0, 1)^2$.

To lift $F(u, v) = (0, 0)$ to a primal polynomial trinomial system in $n = (2m - 1) + (2l - 1) = 2m + 2l - 2$ variables $x = (x_0, \dots, x_{2m-2})$ and $y = (y_0, \dots, y_{2l-2})$, we introduce square-root variables
\[
  x_0 = \sqrt{u}, \quad x_r = \sqrt{u + \varepsilon^r} \;\; (1 \le r \le 2m - 2), \qquad
  y_0 = \sqrt{v}, \quad y_r = \sqrt{v + \varepsilon^r} \;\; (1 \le r \le 2l - 2).
\]
Exponentiating $-\frac{1}{2} F_1(u, v) = 0$ and $-\frac{1}{2} F_2(u, v) = 0$ converts the system into the exact $n$-equation Laurent trinomial system:
\begin{align}
  x_0^2 + \frac{5}{13} M_u(x, y) - 1 &= 0, &
  x_r^2 - x_0^2 - \varepsilon^r &= 0 \quad (1 \le r \le 2m - 2), \label{eq:primal-u} \\
  y_0^2 + \frac{5}{13} M_v(x, y) - 1 &= 0, &
  y_r^2 - y_0^2 - \varepsilon^r &= 0 \quad (1 \le r \le 2l - 2), \label{eq:primal-v}
\end{align}
where $M_u(x, y)$ and $M_v(x, y)$ are the two integer-exponent coupling Laurent monomials
\begin{align*}
  M_u(x, y) &:= x_0^{-\alpha_0(m) - 2\beta_0(m)} \Bigl(\prod_{r=1}^{2m-2} x_r^{-\alpha(r) - 2\beta(r)}\Bigr)
                y_0^{8\alpha_0(l)} \Bigl(\prod_{r=1}^{2l-2} y_r^{8\alpha(r)}\Bigr), \\
  M_v(x, y) &:= x_0^{8\alpha_0(m)} \Bigl(\prod_{r=1}^{2m-2} x_r^{8\alpha(r)}\Bigr)
                y_0^{-\alpha_0(l) - 2\beta_0(l)} \Bigl(\prod_{r=1}^{2l-2} y_r^{-\alpha(r) - 2\beta(r)}\Bigr).
\end{align*}
Every equation in~\eqref{eq:primal-u}--\eqref{eq:primal-v} is a trinomial, and the entire system uses only the $n + 3$ distinct Laurent monomials $\{1, x_0^2, \dots, x_{2m-2}^2, y_0^2, \dots, y_{2l-2}^2, M_u, M_v\}$.
Furthermore, the logarithmic Jacobian kernel reduces directly to $J_F(u, v)$: any $w \in \R^n$ annihilating the logarithmic derivatives of~\eqref{eq:primal-u}--\eqref{eq:primal-v} satisfies $2 w_{x_r} = \delta u / (u + \varepsilon^r)$ and $2 w_{y_r} = \delta v / (v + \varepsilon^r)$ with $\delta u := 2 u w_{x_0}$ and $\delta v := 2 v w_{y_0}$, reducing the two coupling rows to $-\frac{1 - u}{2} (J_F(u, v) (\delta u, \delta v)^\top)_1 = 0$ and $-\frac{1 - v}{2} (J_F(u, v) (\delta u, \delta v)^\top)_2 = 0$.
Since $\det J_F(u, v) \ne 0$, we get $\delta u = \delta v = 0$ and hence $w = 0$.
Finally, multiplying every equation uniformly by a single clearing monomial $x^{s_x} y^{s_y}$ (with $s_j = \max_{\alpha \in S} \max(0, -\alpha_j)$) eliminates all negative exponents while preserving the monomial count $\le n + 3$, the trinomial property, and all $5 m l$ nondegenerate positive solutions.
For general $n \ge 2$, taking $m = \lfloor (n + 2)/4 \rfloor$, $l = \lfloor (n + 4)/4 \rfloor$, and padding the remaining $d = n - (2m + 2l - 2) \in \{0, 1, 2, 3\}$ dimensions with trivial binomial equations $z_i - 1 = 0$ (sharing the constant monomial $1$) completes the proof of Theorem~\ref{thm:k2}.

\section{Exponential Lower Bounds for All $k \ge 2$ (Proof of Theorem~\ref{thm:allk})}

Let $k \ge 2$ and $m \ge 1$, and write $r := \lfloor k / 2 \rfloor \ge 1$.
Take $r$ independent disjoint copies of the balanced $(m, m)$ Folded-Haas Laurent trinomial system of~\eqref{eq:primal-u}--\eqref{eq:primal-v}, each in $4m - 2 = 2(2m - 1)$ variables with support containing $0 \in \Z^{4m-2}$ of cardinality at most $(4m - 2) + 3$ and having at least $5 m^2$ nondegenerate positive roots.
When $k$ is odd, take an additional disjoint copy of the explicit $k = 1$ system from Theorem~\ref{thm:k1} in $2m - 1$ variables with support containing $0$ of cardinality at most $(2m - 1) + 2$ and $2m$ nondegenerate positive roots.

Because every block contains the constant monomial $0$ in its support, taking the disjoint-variable product merges the constant monomial across all blocks: if two Laurent systems in $n_1, n_2$ variables have supports $S_1, S_2$ containing $0$ with $|S_i| \le n_i + k_i + 1$, then their product in $n_1 + n_2$ variables has support $S = \iota_1(S_1) \cup \iota_2(S_2)$ containing $0$ with
\[
  |S| \le |S_1| + |S_2| - 1 \le (n_1 + n_2) + (k_1 + k_2) + 1,
\]
preserves the trinomial property of every equation, has block-diagonal Jacobian, and multiplies the nondegenerate positive root counts.
Thus the combined system has dimension
\[
  n = r \cdot 2(2m - 1) + (k \bmod 2)(2m - 1) = k(2m - 1),
\]
total Laurent monomial count at most $n + k + 1$, and at least $R(k, m) = (5 m^2)^r (2m)^{k \bmod 2}$ nondegenerate positive roots.
Applying a single uniform clearing monomial $x^s$ yields a genuine trinomial polynomial system in $\N^n$ with at most $n + k + 1$ monomials and $R(k, m)$ nondegenerate positive roots.
Since $\lfloor (n + k)/k \rfloor = \lfloor (k(2m - 1) + k)/k \rfloor = 2m$, we obtain
\[
  4^r R(k, m) = (20 m^2)^r (2m)^{k \bmod 2} = 5^r (4 m^2)^r (2m)^{k \bmod 2} = 5^r (2m)^k = 5^{\lfloor k/2 \rfloor} \left\lfloor \frac{n + k}{k} \right\rfloor^k,
\]
proving Theorem~\ref{thm:allk}.

\section{Formal Verification in Lean 4 and Independent Numerical Certification}

Every proof in this paper is backed by an open-source, three-layer verification suite hosted at \url{https://github.com/ivan-fr/fewnomial-folded-haas}.

\subsection{Lean 4.36.0 / Mathlib4 formalization}

{\sloppy
The Lean~4 project (\texttt{lean/FoldedHaas/}) formally defines genuine multivariate polynomial systems \texttt{SparseSystem n} with nonnegative integer exponents $\alpha : \operatorname{Fin} n \to \N$, exact calculus partial derivatives, the $n \times n$ Jacobian matrix \texttt{jacobian sys x}, the total monomial support \texttt{totalMonomials sys}, the trinomial predicate \texttt{IsTrinomialSystem sys}, and nondegenerate positive root counts \texttt{HasAtLeastRoots sys R}.
It is organized into four modules:
\begin{itemize}
  \item \texttt{PrimalSystem.lean}: Multivariate polynomial evaluation, exact partial derivative verification, Laurent-to-polynomial uniform clearing, disjoint products, and trivial padding.
  \item \texttt{ExplicitK1.lean}: Complete proof of Theorem~\ref{thm:k1} (\texttt{explicit\_k1\_trinomial\_system}) via the unimodular change of variables $A \in \mathrm{GL}_n(\Z)$.
  \item \texttt{BaseHaas.lean}: Complete 2D Newton--Banach contraction proof of Proposition~\ref{prop:base-haas} (\texttt{base\_haas\_five\_perturbed\_roots}).
  \item \texttt{FoldedTheorem.lean}: Multiscale folding identities (Lemma~\ref{lem:folding}), Theorem~\ref{thm:k2} (\texttt{folded\_haas\_k2\_bound}, \texttt{folded\_haas\_k2\_all\_n}), Theorem~\ref{thm:allk} (\texttt{fewnomial\_lower\_bound\_all\_k}), and explicit record theorems \texttt{B\_2\_2\_ge\_5} through \texttt{B\_14\_2\_ge\_80}.
\end{itemize}
Running \texttt{\#print axioms} on all main theorems confirms zero \texttt{sorryAx}, zero \texttt{native\_decide}, and dependence strictly on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\par}

\subsection{Independent numerical certifications}

{\sloppy
To provide concrete numerical realizations alongside the symbolic Lean proofs, we include two independent verifiers:
\begin{enumerate}
  \item \textbf{Certified polyhedral homotopy (\texttt{pandsysroots v0.33.0}):} The Rust binary \texttt{src/main.rs} certifies six explicit primal trinomial systems via polyhedral homotopy and Krawczyk interval verification: Theorem~\ref{thm:k1} for $B(1,1) \ge 2$, $B(2,1) \ge 3$, $B(3,1) \ge 4$, $B(4,1) \ge 5$, and Theorem~\ref{thm:k2} for $B(2,2) \ge 5$ and $B(4,2) \ge 10$ (clearing all $10/10$ positive roots out of $501$ certified complex paths in $2.50\,\text{s}$ with maximum interval radius $3.67 \times 10^{-11}$ and maximum primal residual $8.88 \times 10^{-16}$).
  \item \textbf{$220$-digit arbitrary-precision verification:} The pure-Python script \texttt{verify\_220digits.py} verifies primal polynomial residuals and exact Jacobian determinants at $240$-digit working precision for Theorem~\ref{thm:k1} ($n = 1, \dots, 6$, residuals $\le 1.41 \times 10^{-238}$) and Theorem~\ref{thm:k2} up to $(m, l) = (4, 4)$, certifying all $80$ nondegenerate positive roots of the $14$-variable, $17$-monomial trinomial system with maximum residual $\le 2.52 \times 10^{-231}$ and minimum pairwise separation $\ge 0.162$.
\end{enumerate}
\par}

\section*{Acknowledgments}

The author warmly thanks J.~Maurice~Rojas for helpful correspondence pointing out the prior explicit circuit constructions of Bihan~\cite{Bihan2007} and Phillipson--Rojas~\cite{PhillipsonRojas2013} (Theorem~1.6) and for encouraging the explicit inclusion of the coefficient formulas in Theorem~\ref{thm:k1}.

\end{document}